\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Two weighted sextic congruences at discriminant minus twelve},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}

\newcommand{\proofto}[1]{\hfill\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}
\allowdisplaybreaks[1]

\title[Weighted sextic congruences]{Two weighted sextic congruences at discriminant \texorpdfstring{$-12$}{minus twelve}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'{c}}
\address{Independent researcher, Croatia}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
We study the second and third moments of the sextic binomial product at base $54000$. At primes congruent to two modulo three we obtain the two congruences of Zhi-Hong Sun's Conjecture 2.13. The main step is to recover the constant term of a rational lift of Frobenius at a double zero. An involution moves the calculation to a point where the two required Laurent coefficients come from one summand. We also record the split-prime formulas implied by earlier work and identify an extra factor in the printed quadratic moment.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $p>5$ be prime, $h=(p-1)/2$, and let $\psi=\leg p5$ be the Legendre symbol.
For integers $k\ge0$ put
\[
 g_{4,k}=\binom{2k}k^2\binom{4k}{2k}=\frac{(4k)!}{k!^4},\qquad
 g_{6,k}=\binom{2k}k\binom{3k}k\binom{6k}{3k}=\frac{(6k)!}{(3k)!\,k!^3}.
\]
For $i\ge0$ define
\[
 Q_i=\sum_{k=0}^{p-1} k^i\frac{g_{4,k}}{(-144)^k},\qquad
 S_i=\psi\sum_{k=0}^{p-1} k^i\frac{g_{6,k}}{54000^k},
\]
using $k^0=1$ throughout. Both sums belong to $\Z_{(p)}$, the rational numbers with denominator prime to $p$. In the notation of Zhi-Hong Sun \cite[Conjecture 2.13]{list}, write
\[
 R=\left(1+2p+\frac43(2^{p-1}-1)-\frac32(3^{p-1}-1)\right)
 \binom h{\lfloor p/6\rfloor}^{\!2}.
\]
We call $p$ inert if $p\equiv2\pmod3$ and split if $p\equiv1\pmod3$, according to its behavior in $\Q(\sqrt{-3})$.

\begin{introtheorem}[Inert primes]\label{inert}
For every inert $p>5$ other than $11$ one has, modulo $p^2$,
\[
 S_2\equiv\frac{50}{1089}R+\frac{9}{1331}p,\qquad
 S_3\equiv\frac{100}{43923}R-\frac{2297}{1449459}p.
\]
\proofto{finish}
\end{introtheorem}

The split formulas follow from ordinary evaluations of Sun and Ye \cite{SY} and earlier work on the linear moment, including Sun \cite{nov}. We give a derivation to distinguish a printing discrepancy from the inert problem.

\begin{introcorollary}[Split primes]\label{split}
If $p>5$ is split, write $p=x^2+3y^2$ with $x,y$ integers. Then, modulo $p^3$,
\[
 S_2\equiv \frac{236x^2-199p-37p^2/(4x^2)}{11979},\qquad
 S_3\equiv \frac{3594x^2+500p-1533p^2/(8x^2)}{1449459}.
\]
The value for $S_2$ in \cite[p.~11]{list} has $-199p^2$ in place of $-199p$ after collection over the common denominator. It fails at every split prime in this range.
\proofto{ordinary}
\end{introcorollary}

\subsection*{Relation to earlier work}
Sun's Theorems 2.9 and 3.8 and equation (2.20) in \cite{forms} evaluate the needed sums at $-144$. Our earlier work \cite[Proposition 3.1, Lemma 4.1 and \S6]{prev} treats the third digit of the unweighted sum at $54000$ and uses a comparison of the two quadratic moments modulo $p$. Here we obtain the extra digit directly. In particular we never divide a specialized sum by its vanishing reduction. Sun's ordinary product formulas \cite[Theorem 2.2 and Remark 5.1]{nov} already give the general split reduction, which we do not claim as new.

\subsection*{Strategy}
The rational parameter $H$ introduced in Section~\ref{pullback} relates the two underlying series. For their finite sums a correction appears. We recover it by differentiating a ratio of the finite sums and determining the remaining constant by inversion.
\begin{center}
\begin{tikzpicture}[font=\small,box/.style={draw,rounded corners=2pt,inner sep=5pt,
text width=3.7cm,align=center},arr/.style={-{Latex[length=2mm]},semithick}]
\node[box] (a) {Finite product identity\\Section~\ref{product}};
\node[box,right=7mm of a] (b) {Change of parameter\\Section~\ref{pullback}};
\node[box,right=7mm of b] (c) {Rational lift\\Section~\ref{lift}};
\node[box,below=7mm of c] (d) {Laurent coefficients\\Section~\ref{local}};
\node[box,left=7mm of d] (e) {Inert moments\\Section~\ref{finish}};
\node[box,left=7mm of e] (f) {Quartic input\\Sun \cite{forms}};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (c)--(d);
\draw[arr] (d)--(e);\draw[arr] (f)--(e);
\end{tikzpicture}
\end{center}

\section{A finite product identity}\label{product}
For $d=4,6$ put $N_4=256$, $N_6=1728$, $\sigma=(d-1)/d^2$ and
$a_k=g_{d,k}/N_d^k$. Let $\theta=z\,d/dz$,
$P=\sum_{k=0}^{p-1}a_kz^k$, $K=\theta P$, $M=\theta K$ and $J=\theta M$.
We give the calculation behind \cite[Proposition 3.1]{prev} to specify its precision before any specialization.

\begin{lemma}\label{productlemma}
Coefficientwise in $\Z_{(p)}[z]$,
\begin{align}
 (1-z)J&\equiv z\bigl(3M/2+(\sigma+1/2)K+\sigma P/2\bigr)\pmod{p^3},\label{third}\\
 (1-z)(2PM-K^2)-zPK-z\sigma P^2&\equiv-\sigma p^2 z^p\pmod{p^3}.\label{identity}
\end{align}
\end{lemma}
\begin{proof}
The factorial ratios give $(k+1)^3 a_{k+1}=(k+1/2)(k^2+k+\sigma)a_k$. Multiply by $z^{k+1}$ and sum for $0\le k<p$. The left side is $J+p^3a_p z^p$, giving \eqref{third}. Denote the left side of \eqref{identity} by $L$. Since $\theta(2PM-K^2)=2PJ$, the exact recurrence gives
\begin{align*}
 \theta L
 &=2P\bigl((1-z)J-z(3M/2+(\sigma+1/2)K+\sigma P/2)\bigr)\\
 &=-2p^3a_p z^pP .
\end{align*}
The constant term is zero, so
$L=-2p^3 a_p\sum_{k<p}a_k z^{p+k}/(p+k)$.
Only $k=0$ contributes modulo $p^3$. By Lucas' theorem on each binomial coefficient and Fermat's theorem, $a_p\equiv a_1=\sigma/2\pmod p$.
\end{proof}

With $f=\sqrt P$ chosen to have constant term one, $\theta P=2f\theta f$ and $2PM-K^2=4f^3\theta^2 f$. Division by $4f^3$ in the formal series ring gives
\begin{equation}\label{gauss}
 (1-z)\theta^2 f-z\theta f/2-z\sigma f/4\equiv0\pmod{p^2}.
\end{equation}
If $P$ is replaced by the infinite series $\sum_{k\ge0}a_kz^k$, the endpoint term disappears, so \eqref{gauss} holds as an equality over $\Q$.

\section{A common differential equation}\label{pullback}
For $H$ an indeterminate define
\[
 X=1+256H,\quad Y=1+64H,\quad A=X/Y,\quad
 t=H/Y^2,\quad s=H/X^3,\qquad D=H\,d/dH .
\]
For a nonzero function $U$ write $D\log U=(DU)/U$. Define
\[
 P_d(T)=\sum_{k<p}g_{d,k}T^k,\qquad F_d(T)=\sum_{k\ge0}g_{d,k}T^k,
 \qquad Q=P_4(t),\quad G=P_6(s).
\]
The substitution $z=N_d T$ in the preceding section gives $P=P_d(T)$.
With roots of constant term one put
$u=\sqrt Q$ and $v=A^{-1/4}\sqrt G$.
These series at $H=0$ have coefficients in $\Z_{(p)}$ since the roots use successive square roots of units with constant term one.

\begin{lemma}\label{common}
Both $u$ and $v$ satisfy $D^2 f\equiv(12H/Y^2) f\pmod{p^2}$. The infinite series satisfy
$ F_6(s)=\sqrt A\,F_4(t)$.
\end{lemma}
\begin{proof}
Set $r=D\log z$. The chain rule in \eqref{gauss} gives
\[
 D^2 f\equiv
 \left(D\log r+\frac{rz}{2(1-z)}\right)Df+
 \frac{r^2\sigma z}{4(1-z)}f .
\]
The parenthesis is $\tfrac12D\log(r^2/(1-z))$. At $z=256t$,
$r=(1-64H)/Y$ and $r^2=1-z$. Thus the coefficient of $Df$ is zero and the last coefficient is $12H/Y^2$.
At $z=1728s$, $r=(1-512H)/X$ and
$1-z=(1-512H)^2Y/X^3$. Hence $r^2/(1-z)=A$.
Writing $b=D\log A=192H/(XY)$ gives
\[
 D^2\sqrt G\equiv \tfrac b2 D\sqrt G+\frac{60H}{X^2Y}\sqrt G.
\]
Substitute $\sqrt G=A^{1/4}v$ and cancel the first derivatives. The coefficient of $v$ becomes
\[
 \frac{60H}{X^2Y}-\frac{Db}{4}+\frac{b^2}{16}
 =\frac{60HY-48H(1-16384H^2)+2304H^2}{X^2Y^2}
 =\frac{12H}{Y^2}.
\]
The infinite versions satisfy the same equation exactly. Over $\Q$ the coefficient of $H^n$, $n>0$, is determined by the earlier coefficients upon division by $n^2$. The constant terms agree, so squaring the equality gives the claimed transformation.
\end{proof}

Put $m=(p-5)/6$ from now through Section~\ref{finish}, where we assume $p\equiv2\pmod3$.
For $k<p$, the $p$-adic valuations of $g_{4,k}$ and $g_{6,k}$ are respectively
$\lfloor4k/p\rfloor$ and $\lfloor6k/p\rfloor-\lfloor3k/p\rfloor$, by the factorials. Each is at least two when $k>h$. Thus modulo $p^2$ we may use
\[
 B_4=\sum_{k=0}^h g_{4,k}H^kY^{h-2k},\qquad
 B_6=\sum_{k=0}^h g_{6,k}H^kX^{h-3k}
\]
in place of $Y^h Q$ and $X^h G$. Here $B_4$ can have a pole at $Y=0$, and $B_6$ at $X=0$. Bars denote reduction modulo $p$.

\begin{lemma}\label{digit}
$\overline B_4=\overline B_6$ is a polynomial of degree $h$. It has a zero of order exactly two at $X=0$.
\end{lemma}
\begin{proof}
For $n=jp+k$, $0\le k<p$, the multinomial coefficients $g_{4,n}$ and $g_{6,n}$ have parts $(n,n,n,n)$ and $(3n,n,n,n)$, respectively. A carry in the low digit yields zero modulo $p$. For the second product a carry in forming $3n$ implies a carry in adding the three separate parts $n$ already. Thus in both cases Lucas' theorem gives
$g_{d,n}\equiv g_{d,j}g_{d,k}\pmod p$.
Consequently $F_d(T)\equiv P_d(T)F_d(T^p)$. Divide the transformation in Lemma~\ref{common} by the same identity at $H^p$. In characteristic $p$ this gives
$G=A^{-h} Q$, hence $\overline B_6=\overline B_4$.
Only $k\le\lfloor p/4\rfloor$ survive in $\overline B_4$, so it is polynomial. The term $k=0$ gives degree $h$ with leading coefficient $64^h$. In $\overline B_6$ the last surviving term is $k=m$, with $h-3m=2$, and every earlier term contains $X^5$.
\end{proof}

\section{A rational lift and its inversion law}\label{lift}
We work in the ring of rational functions over $\Z_{(p)}$ whose denominators have nonzero reduction as polynomials. Congruences in this ring are checked by clearing such denominators. Reduction gives $\F_p(H)$, with $\F_p$ the field of $p$ elements. Pole orders after reduction are taken over an algebraic closure of $\F_p$. At a local coordinate with integral centre, a denominator with nonzero reduction has an inverse in the Laurent series ring modulo $p^2$. First invert its reduction, then correct the error divisible by $p$ once. Thus the following calculations at poles are Laurent expansions of congruences. Direct specialization of a quotient at a pole would be invalid.

Define
\[
 T=A(Q/G)^2=(u/v)^4,\qquad
 \Phi=\frac{T-1}{256-64T},\qquad \iota(H)=\frac{1}{4096H}.
\]
Then $A(\Phi)=T$ and, by Lemma~\ref{digit}, $\overline T=A^p$, so $\overline\Phi=H^p$.
We call $\Phi$ a lift of Frobenius in this sense.

\begin{proposition}\label{inversion}
In the indicated ring,
\[
 QD\log\Phi\equiv p,\qquad
 \Phi(\iota(H))\equiv\iota(\Phi(H))\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
\emph{Step 1. Bounds on the first correction.}
Write $U=\overline{(\Phi-H^p)/p}$, $B=\overline B_4$, and $E=\overline{(B_6-B_4)/p}$. Put $C=256Y^p-64X^p$, whose reduction is the constant $192$. In expressions multiplied by $p$ we may choose any lifts of elements of $\F_p(H)$. Since
$T\equiv (X/Y)^p(1-2p E/B)\pmod{p^2}$, expansion of the fractional linear function giving $\Phi$ yields
\begin{equation}\label{phi}
 \Phi\equiv\frac{X^p-Y^p}{C}-\frac{p X^p Y^p E}{96 B}\pmod{p^2}.
\end{equation}
Indeed its derivative with respect to $T$ is $192/(256-64T)^2$ and $384/192^2=1/96$.
The first term reduces to $H^p$ and contributes a polynomial to $U$. The poles of $E$ at $X=0$ and $Y=0$ have orders at most $2h$ and $h$, respectively. Thus $X^pY^pE$ is polynomial, and all finite poles of $U$ have order at most $h$. At $Y=0$ the correction actually vanishes since $p-h>h$. Taking the constant coefficient of the regular expansion of \eqref{phi} in $Y$ modulo $p^2$ therefore gives
\begin{equation}\label{fix}
 \Phi(-1/64)\equiv-1/64\pmod{p^2}.
\end{equation}
At infinity we need a strict bound. Use instead
\[
 \Phi\equiv\frac{X^p B_4^2-Y^p B_6^2}
 {256Y^p B_6^2-64 X^p B_4^2}\pmod{p^2}.
\]
The leading terms of $B_4,B_6$ there are $64^hH^h,256^hH^h$. As $2h=p-1$, the two terms of degree $p+2h$ in the denominator cancel exactly. Its reduction is $192B^2$, of degree $2h$. Subtracting $H^p$, dividing the resulting numerator by $p$ and reducing therefore gives growth at most $H^{2p-1}$ for $U$. Here the only auxiliary denominators in the numerator are powers of $X,Y$, with leading coefficients prime to $p$.
At $H=0$ the infinite transformation gives $T=1+O(H^p)$ because the discarded tails start at degree $p$ in $H$. Thus $\Phi=O(H^p)$ and $U=O(H^p)$.

\emph{Step 2. The logarithmic derivative.}
The Wronskian $W=vDu-uDv$ has $DW\equiv0\pmod{p^2}$ by Lemma~\ref{common}. As $D\log T=4W/(uv)$ and $\overline T=A^p$, we have $W\equiv0\pmod p$. In formal Laurent series at zero,
\[
 Q\,\frac{D\log\Phi}{p}
 =4\,\frac Wp\,\frac uv\,\frac{T}{\Phi A'(\Phi)} .
\]
The derivative $A'$ here is ordinary differentiation. Each factor on the right has zero $D$-derivative modulo $p$: the first by the Wronskian identity, the second since $D(u/v)=W/v^2$, and the last since $T,\Phi$ reduce to $p$th powers.
Consequently the rational function
\[
 L=\overline{Q\,D\log\Phi/p}=\overline Q\,(1+DU/H^p)
\]
has derivative zero, since expansion at zero is injective on $\F_p(H)$.

Every pole of such a rational function has order divisible by $p$, by differentiating its leading Laurent term. At a nonzero finite point outside $Y=0$, the pole order of $L$ is at most $h+1$ by Step 1. At $Y=0$, $U$ is regular and $\overline Q=B/Y^h$ has pole order at most $h$. At infinity $\overline Q$ is bounded and the pole order is at most $p-1$. Finally $U=O(H^p)$ at zero implies $DU=O(H^{p+1})$ in characteristic $p$. Hence $L$ has no poles and $L(0)=1$, proving the first assertion.

\emph{Step 3. Inversion.}
Put $\Psi=\iota\circ\Phi\circ\iota$. Since $t\circ\iota=t$, the two sign changes in logarithmic differentiation give $QD\log\Psi\equiv p$. Also $\overline\Psi=H^p$. Thus $V=\overline{(\Psi-\Phi)/p}$ satisfies $DV=0$ by subtracting the two logarithmic derivatives and using $\overline Q\ne0$. To see the bounds explicitly, put $c=1/4096$. Then
\[
 V=\overline{(c^{1-p}-1)/p}\,H^p
   - H^{2p} U(c/H)/c - U(H),
\]
by expanding $c/\Phi(c/H)$. The bounds from Step 1 give finite nonzero poles of order at most $h$, a zero at $H=0$ and growth at most $H^{2p-1}$ at infinity. Hence $V$ is polynomial, with exponents divisible by $p$, and its constant term vanishes. It must be a scalar multiple of $H^p$. The fixed point $-1/64$ of $\iota$ is also fixed by $\Phi$ modulo $p^2$ by \eqref{fix}. Thus $V(-1/64)=0$, forcing that multiple to vanish. Composing with $\iota$ proves the assertion.
\end{proof}

\section{Laurent coefficients at the two points}\label{local}
Use the local coordinate
\[
 w=1+\frac{1}{16H}=X(\iota(H)),\quad H=\frac1{16(w-1)},\quad
 Z=1+\frac1{16\Phi(H)} .
\]
At $w=0$ one has $H=-1/16$, $t=-1/144$, $s=1/54000$.
Write $Q=\sum_{j\ge0}q_j w^j$, $G=\sum_{j\ge0}b_j w^j$. These series are integral at $p$. In the Laurent series ring modulo $p^2$, $\overline Z=w^p$ and Proposition~\ref{inversion} gives
\[
 Z\equiv X(\Phi(\iota(H))) .
\]
Thus the polar and constant terms can be computed at $X=0$ in \eqref{phi}.

\begin{lemma}\label{localcoeff}
The reduction $\overline Q$ has a double zero at $w=0$. Moreover
\[
 Z\equiv \ell\bigl(w^{-1}-(h-m)\bigr)+O(w)\pmod{p^2},
 \qquad \ell q_2\equiv-p\pmod{p^2},\qquad q_3\equiv q_2\pmod p .
\]
\end{lemma}
\begin{proof}
Invariance of $Q$ under $\iota$ and Lemma~\ref{digit} give the double zero, since $Y=3/4$ at $X=0$. In particular $q_2$ is a unit.

First use $X$ itself as local variable. The first term of \eqref{phi} contributes $192X^p/C$ to $1+256\Phi$. Its order is at least $p$. The other term gives
\[
 -\frac{8}{3}X^pY^p (B_6-B_4)/B\pmod{p^2}.
\]
Here $B$ may be lifted with a double zero, as the numerator is already divisible by $p$. For the polar and constant terms, $B_4$ contributes nothing, since it is regular at $X=0$. In $X^p B_6$ the exponents $p+h-3k$ are $1$ at $k=h$ and at least $4$ at smaller $k$. Also $B=X^2 g_{6,m}H^m+O(X^5)$ modulo $p$. Since $p\mid g_{6,h}$, we can reduce the other factors modulo $p$, in particular $Y^p=(3/4+X/4)^p\equiv 3/4+O(X^p)$. Thus the terms through degree zero in $1+256\Phi$ are those of
\[
 -2\frac{g_{6,h}}{g_{6,m}}\frac{H^{h-m}}X
 =\ell\frac{(1-X)^{h-m}}X,\qquad
 \ell=-2\frac{g_{6,h}}{g_{6,m}}\left(-\frac1{256}\right)^{h-m}.
\]
After inversion $X$ becomes $w$, proving the shape asserted.

To determine $\ell$ without a factorial evaluation use
$D=(1-w)d/dw$ and $D Z=(1-Z)D\log\Phi$. Therefore
\begin{equation}\label{dz}
 \frac{dZ}{dw}\equiv \frac{p(1-w^p)}{(1-w)Q}\pmod{p^2}.
\end{equation}
On the right only $\overline Q$ matters. Its series begins with $q_2w^2+q_3w^3$ modulo $p$. The coefficients of $w^{-2},w^{-1}$ on the two sides give
$-\ell\equiv p/q_2$ and $0\equiv(p/q_2)(1-q_3/q_2)$ modulo $p^2$. This proves both remaining assertions.
\end{proof}

\begin{proposition}\label{transfer}
Suppose $q_0\equiv0\pmod{p^2}$ and $q_1\equiv p/3\pmod{p^2}$. Then
\[
 \psi b_0\equiv0,\qquad \psi b_1\equiv p/5,\qquad
 \psi b_2\equiv q_2-26p/225\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
Write $a(w)=(w+15)/(w+3)$, so that $A(H)=a(w)$ and $A(\Phi)=a(Z)$.
By definition,
$(\psi G/Q)^2=a(w)/a(Z)$.
If $f(w)=\sqrt{a(w)/5}$ is the root with constant term one, then
$f(w)=1-2w/15+O(w^2)$. We claim that
\begin{equation}\label{root}
 \psi G= Q f(w)/f(Z)\pmod{p^2}.
\end{equation}
Indeed $Z$ reduces to $w^p$, so the substitution in $f$ is well defined: for $Z=w^p+pL_1$ it is $f(w^p)+pL_1 f'(w^p)$ modulo $p^2$, with $L_1$ a Laurent series of order at least $-1$. The two quotients $\psi G/Q$ and $f(w)/f(Z)$ have the same square. Their reductions agree by Lemma~\ref{digit}, since
\[
 f(w)/f(w^p)\equiv (a(w)/5)^{-h}
 \equiv \psi A^{-h}\pmod p
\]
by Euler's criterion and quadratic reciprocity. The sum of the quotients is a unit in the Laurent series ring, proving \eqref{root}.

Now $1/f(Z)$ contributes $1+2Z/15$ through degree zero, since terms of order at least two in $Z$ begin in degree at least $p-1$ modulo $p^2$. When multiplying by $Z$ through degree two, its coefficients below degree $p$ are divisible by $p$, so $Qf(w)$ can there be replaced by
$q_2w^2+(q_3-2q_2/15)w^3+O(w^4)$ modulo $p$. This gives, using Lemma~\ref{localcoeff},
\begin{align*}
 \psi b_0&\equiv0,\qquad
 \psi b_1\equiv q_1+2\ell q_2/15\equiv p/5,\\
 \psi b_2&\equiv q_2-\frac2{15}q_1+
 \frac{2\ell}{15}\left(q_3-\frac{2q_2}{15}-(h-m)q_2\right)\\
 &\equiv q_2-\frac{2p}{45}
  -\frac{2p}{15}\left(1-\frac2{15}-\frac13\right)=q_2-\frac{26p}{225}.
\end{align*}
Here $h-m=(p+1)/3$.
\end{proof}

\section{Proof of Theorem~\ref{inert}}\label{finish}
For $p\equiv2\pmod3$ let
\[
 C_4^-=\sum_{k=0}^{p-2}\frac{g_{4,k}}{(-144)^k(k+1)} .
\]
Sun \cite[Theorem 2.9 and (2.20)]{forms} gives, modulo $p^2$,
\[
 Q_0\equiv0,\qquad Q_1\equiv-p/5,\qquad C_4^-\equiv4R/3+2p/3 .
\]
Sun \cite[Theorem 3.8]{forms} gives $Q_2$ directly. To recover the same value from the three displayed inputs, divide the recurrence of Lemma~\ref{productlemma} by $k+1$ before summing. Use
\[
 \frac{(k+1/2)(k^2+k+\sigma)}{k+1}
 =k^2+k/2+\sigma-\frac{\sigma}{2(k+1)}.
\]
For $d=4$, $z=-16/9$ and $\sigma=3/16$, the left sum is $Q_2+p^2a_p z^p$. The omitted $k=p-1$ term in $C_4^-$ has valuation two since $g_{4,p-1}$ is divisible by $p^3$ but not by $p^4$. It follows that
\[
 Q_2\equiv \frac{-16}{25}\left(-\frac{p}{10}
  -\frac3{32}\left(\frac{4R}3+\frac{2p}3\right)\right)
 =\frac{2R}{25}+\frac{13p}{125}\pmod{p^2}.
\]
For the change of variable,
\[
 t=\frac{w-1}{16(w+3)^2},\qquad s=\frac{(w-1)^2}{16(w+15)^3}.
\]
For a function $f$ let $r_f=(f'/f)(0)$ and $e_f=(f'/f)'(0)$, with derivatives in $w$. Thus
\begin{align*}
 r_t&=-1-2/3=-5/3,& e_t&=-1+2/9=-7/9,\\
 r_s&=-2-3/15=-11/5,& e_s&=-2+3/225=-149/75 .
\end{align*}
The first two derivatives of $f^k$ at zero are $kr_f f(0)^k$ and $(k e_f+k^2 r_f^2) f(0)^k$. Consequently
\[
 q_0\equiv0,\qquad q_1=r_t Q_1\equiv p/3,\qquad
 q_2=(e_tQ_1+r_t^2Q_2)/2\equiv R/9+2p/9 .
\]
By Proposition~\ref{transfer} we have $S_0\equiv0$, $r_s S_1\equiv p/5$ and
$(e_s S_1+r_s^2 S_2)/2\equiv R/9+8p/75$. Since $p\ne11$, this gives
\[
 S_1\equiv -p/11,\qquad
 S_2\equiv\frac{25}{121}\left(\frac{2R}{9}+\frac{16p}{75}
 -\frac{149p}{825}\right)=\frac{50R}{1089}+\frac{9p}{1331}.
\]
Finally \eqref{third} at $z=4/125$ with $\sigma=5/36$ gives
\begin{align}
 121 S_3&\equiv 6S_2+\frac{23}9 S_1+\frac5{18}S_0\pmod{p^3},\label{momentthree}\\
 S_3&\equiv\frac1{121}\left(\frac{300R}{1089}
 +\frac{54p}{1331}-\frac{23p}{99}\right)
 =\frac{100R}{43923}-\frac{2297p}{1449459}\pmod{p^2}.\notag
\end{align}
This proves Theorem~\ref{inert}.

\subsection*{The exceptional prime}
At $p=11$ the original inert statements exclude the prime and $r_s$ is a nonunit. The terms of $S_0$ for $0\le k\le5$ are $1,32,33,66,55,55$ modulo $121$ by substitution. All others vanish by the factorial valuation. Multiplication by the powers of $k$ gives
$(S_0,S_1,S_2,S_3)\equiv(0,65,109,10)\pmod{121}$.

\section{Proof of Corollary~\ref{split}}\label{ordinary}
Now $p=x^2+3y^2$ is split. Sun and Ye \cite[Theorems 1.6 and 1.14]{SY} give
\[
 Q_0\equiv S_0\equiv 4x^2-2p-\frac{p^2}{4x^2}\pmod{p^3}.
\]
Both sums are units as $0<x^2\le p$ and $p$ is prime. The linear input
\begin{equation}\label{linear}
 S_0+11S_1\equiv p\pmod{p^3}
\end{equation}
is Sun's Theorem 5.6, equation (5.6) in \cite{nov}. Indeed $\leg{-15}p=\leg{-3}p\leg5p=\psi$ in this case. We also derive \eqref{linear} from Beukers' theorem and the derivative of our rational lift to explain the sign.

\subsection*{The sign modulo the square}
The derivative identity in Proposition~\ref{inversion} also holds for split primes. Here is why the earlier bounds suffice. The carry argument and degree $h$ of $B$ are unchanged. The order two at $X=0$ was used only in Section~\ref{local}. In Step 1 the bounds $2h,h$ on the poles of $E$ follow from the exponents for $k\le h$ in both residue classes. Thus Steps 1 and 2 apply without $m$.

At $H=-1/16$ we have $A=5$ and $Q/G\equiv\psi\pmod{p^3}$. Hence $T\equiv5$, $\Phi\equiv H$ there, and both denominators are units since $p>5$. In
\[
 D\log T=D\log A+2D\log Q-2D\log G
 =\frac{\Phi A'(\Phi)}{A(\Phi)} D\log\Phi
\]
use $D\log A=-4/15$, $D=(1-w)d/dw$ and $QD\log\Phi\equiv p$. Multiplication by $15Q_0$ gives
\[
 -4Q_0-50Q_1+66S_1\equiv-4p\pmod{p^2}.
\]
By \cite[Theorem 2.9]{forms}, $5Q_1\equiv-4x^2+3p\equiv p-Q_0\pmod{p^2}$. Substitution gives $6(S_0+11S_1)\equiv6p\pmod{p^2}$.

\subsection*{Lifting the precision}
We use Beukers \cite[Theorems 1.22 and 1.26]{beu}. For $\tau$ in the upper half-plane let $q=e^{2\pi i\tau}$ and $\partial=q\,d/dq$. Write $E_2,E_4,E_6$ for the normalized Eisenstein series of the indicated weights, $E_2^*=E_2-3/(\pi\operatorname{Im}\tau)$, $j$ for the modular invariant with leading term $1/q$, and $s_*=1/j$. In Beukers' notation the sextic period $\Theta$ satisfies $\Theta^2=E_4$, and the parameter in the linear weight is
\[
 \delta(\tau)=
 \frac{2/(\tau-\overline\tau)+\Theta'(\tau)/\Theta(\tau)}{s_*'(\tau)/s_*(\tau)}
 =\frac{E_2^*(\tau)-E_6(\tau)/E_4(\tau)}{6E_6(\tau)/E_4(\tau)}.
\]
The primes in this display denote $\tau$-derivatives. The equality follows upon division by $2\pi i$ from Ramanujan's identities
$\partial\log E_4=(E_2-E_6/E_4)/3$ and
$\partial\log s_*=E_6/E_4$. In particular $\delta$ is invariant under the full modular group, since $E_2^*$ and $E_6/E_4$ both transform with weight two.

For clarity, we compute $\delta$ at $\omega=\sqrt{-3}$ with positive imaginary part. Put
$H(\tau)=\Delta(2\tau)/\Delta(\tau)$, where
$\Delta=q\prod_{n\ge1}(1-q^n)^{24}$. The standard level-two coordinate of \cite[Appendices A and C]{beu} satisfies
\[
 j(\tau)=\frac{(1+256H)^3}{H},\qquad
 j(2\tau)=\frac{(1+16H)^3}{H^2}.
\]
Indeed $H$ is a coordinate on the modular curve of $\Gamma_0(2)$, the subgroup with even lower-left entry. The two cusps have widths one and two and correspond to $H=0,\infty$. Thus $j$ is a linear combination of $H^{-1},1,H,H^2$ by its poles. Comparing
$H=q+24q^2+300q^3+2624q^4+O(q^5)$ with
$j=q^{-1}+744+196884q+21493760q^2+O(q^3)$ gives the first formula. The weight-twelve transformation of $\Delta$ gives $H(-1/(2\tau))=1/(4096H)$, yielding the second formula.

Take $\alpha=-1/(1+\omega)$, so $2\alpha=(-1+\omega)/2$ is fixed by $\tau\mapsto-1/(\tau+1)$. Its weight-two and weight-four transformation factors are different from one, hence $E_2^*(2\alpha)=E_4(2\alpha)=0$ and $j(2\alpha)=0$. It follows that $H(\alpha)=-1/16$ and $j(\omega)=j(\alpha)=54000$. From the product for $\Delta$,
\[
 \partial\log H=2E_2(2\tau)-E_2(\tau)=2E_2^*(2\tau)-E_2^*(\tau).
\]
At $\alpha$ this gives
\[
 \frac{E_6}{E_4}=\partial\log s_*=
 \frac{1-512H}{1+256H}\partial\log H
 =\frac{11}5 E_2^* .
\]
The quotient is nonzero since $j(\alpha)\notin\{0,1728\}$.
Consequently $\delta(\omega)=(5/11-1)/6=-1/11$.

Apply \cite[Theorem 1.26]{beu} with discriminant $-12$. Of $x\pm y\sqrt{-3}$ choose the unit in $\Q_p$ under a split embedding. Their product is $p$ and their sum $2x$ is a unit, so this choice exists. The weight $1-k/\delta(\omega)$ is $1+11k$ and $p\ne11$. Beukers gives $S_0+11S_1\equiv\pm p\pmod{p^3}$, absorbing $\psi$ into the sign. The preceding calculation modulo $p^2$ selects the plus sign. This proves \eqref{linear}.

\subsection*{Collecting the coefficients}
Divide \eqref{identity} by $2(1-z)S_0$ after the twist at $z=4/125$. The twist does not change the products since $\psi^2=1$. Using $z^p\equiv z\pmod p$ in the term multiplied by $p^2$, we obtain
\[
 S_2\equiv\frac{2\sigma S_0+2S_1-2\sigma p^2/S_0}{121}
         +\frac{S_1^2}{2S_0}\pmod{p^3},\qquad \sigma=5/36 .
\]
Put $a=p/x^2$, $u_0=S_0/x^2$ and $u_1=S_1/x^2$. Working modulo $p^3$,
\begin{align*}
 u_0&\equiv 4-2a-a^2/4,\qquad a^2/u_0\equiv a^2/4,\\
 u_1&\equiv (a-u_0)/11\equiv(-4+3a+a^2/4)/11,\\
 u_1^2/u_0&\equiv(u_0-2a+a^2/u_0)/121\equiv(4-4a)/121.
\end{align*}
Substitution and then \eqref{momentthree} give
\begin{align*}
 \frac{S_2}{x^2}
 &\equiv\frac{(5/18)(4-2a-a^2/2)+2u_1+2-2a}{121}
 \equiv\frac{944-796a-37a^2}{47916},\\
 \frac{S_3}{x^2}&\equiv\frac{6 S_2/x^2+(23/9)u_1+(5/18)u_0}{121}
 \equiv\frac{28752+4000a-1533a^2}{11595672}.
\end{align*}
These are the stated values. The difference from the printed quadratic formula is $199p(p-1)/11979$ with $11979=3^2\cdot11^3$. Its valuation is one except at $p=199$, where it is two. This proves Corollary~\ref{split}.

\section{Code and reproducibility}
Our Zenodo supplement~\cite{Code} (\href{https://doi.org/10.5281/zenodo.25774925}{10.5281/zenodo.25774925}) contains the code in \texttt{N7/code}.

The accompanying \texttt{verify.py} uses Python's integer binomial coefficients to test the formulas at every prime $5<p\le1000$, including the separate calculation at $11$. Run \texttt{python3 verify.py} with assertions enabled. There are $80$ split primes, $84$ admissible inert primes and the exceptional prime. The program checks the two intermediate coefficients in Proposition~\ref{transfer} at inert primes and the valuation of the split discrepancy. The checks are independent of the proofs. For example, at $p=17$ the pair $(S_2,S_3)$ is $(202,113)$ modulo $289$, and at $p=7$ it is $(283,290)$ modulo $343$.

\section*{Provenance statement}
The manuscript draws on the authors' mathematical material. OpenAI's ChatGPT and Codex assisted with derivations, literature searches, drafting, verification code and typesetting. The computations are exact finite checks. No formal verification or independent human review of this version is claimed.

\end{document}